\documentclass[11pt,a4paper]{article}
\usepackage[width=155mm,height=237mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[breaklinks,hidelinks]{hyperref}
\hypersetup{pdftitle={Minimal codimension-eight foliations on the complex Cayley plane},
 pdfauthor={Diwei Li}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\g}{\mathfrak g}
\newcommand{\D}{\widehat D}
\newcommand{\Om}{\Omega}
\newcommand{\w}{\omega}
\newcommand{\lev}{{}^{L}W}
\newcommand{\ev}{\mathrm{even}}
\newcommand{\od}{\mathrm{odd}}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Spin}{Spin}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Pic}{Pic}
\title{\bfseries Minimal codimension-eight foliations\\on the complex Cayley plane}
\author{Diwei Li\\[-2pt]\small\texttt{dliaf@connect.ust.hk}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Through two general points of the complex Cayley plane $X=E_6/P_1$ passes
a unique eight-dimensional quadric. Fixing one point gives a foliation
of codimension eight. We prove that every foliation of this codimension
and minimum degree arises from a unique point of $X$. In fact, the
pointwise Pl\"ucker equations on $\PP H^0(X,\Omega_X^8(8))$ alone cut out
$X$ scheme-theoretically in its embedding by $|\OO_X(4)|$. Thus every
nonzero pointwise decomposable section is integrable. The key calculation
identifies the normal part of a second derivative with the two-by-two
minors of Clifford multiplication. Varying the evaluation point then
determines the full tangent space. We also give equivariant presentations
of the graded modules of twisted forms on $E_6/P_1$ and $E_7/P_7$.
\end{abstract}

\section{Introduction}
Fix a point $x$ of the complex Cayley plane $X$. The octonionic lines
through $x$ form a smooth quadric $Q'_x$ of dimension eight. Each such
line is itself a smooth eight-dimensional quadric in $X$. A general
point $z$ belongs to just one of them, so there is a rational map
\[
       \pi_x\colon X\dashrightarrow Q'_x,\qquad
       z\longmapsto \text{the octonionic line through }x\text{ and }z.
\]
Benedetti, Kuster and Muniz \cite[Proposition~5.8]{BKM} showed that
the fibres of $\pi_x$ define a foliation of minimum degree in
codimension eight. In their introduction and at the beginning of
Section~5 they ask whether their families fill irreducible components and
whether they account for all foliations of the given degree.
We answer both questions for this family.

Write $L=\OO_X(1)$ for the ample generator of $\Pic(X)$ and put
$H=H^0(X,\Om_X^8\otimes L^8)$. Projective spaces parametrize lines.
Let $D\subset\PP H$ be the scheme defined by pulling back the
Pl\"ucker quadrics under evaluation at every point of $X$. A section
represents a point of $D$ precisely when each of its values is zero
or decomposable. Let $F\subset D$ be the subscheme obtained by imposing
the Frobenius equations as well. Write $[\sigma_x]$ for the line of
defining forms of $\pi_x$.

\begin{theorem}\label{main}
The map $x\mapsto[\sigma_x]$ identifies $X$ with both $D$ and $F$ as
projective schemes. It is the complete embedding by $|L^4|$ in
$\PP H=\PP(V_{4\w_1})$. In particular, $D$ and $F$ are smooth and
irreducible of dimension $16$. Every codimension-eight foliation of
degree $-1$ on $X$ has a unique centre $x$.
\end{theorem}

Here a codimension-$p$ foliation with normal determinant $L^m$ has
degree $m-p-1$, following \cite{BKM}. The vanishing in
\eqref{eight} below makes $-1$ the minimum in codimension eight.
The scheme in the theorem parametrizes defining forms. We make no
claim about a moduli functor of flat families of singular sheaves.

\subsection*{The tangent-space calculation}
The space $H$ has dimension $19305$, yet it suffices to test a
symmetric tensor on the $16$-dimensional space $T_xX$. Indeed, the
centres form the unique closed orbit $Y$ in $\PP H$. Every component
of $D$ contains $Y$. At a highest-weight vector $v$ above $Y$, the
parabolic grading puts the tangent space to the cone over $Y$ in
grades zero and one. Any extra tangent direction to the cone over
$D$ would force one in grade two. All vectors in that grade are
second derivatives of a lift of the orbit.

To test such a derivative, hold $z$ fixed and vary the centre $x$.
The kernel of the evaluated form moves with the tangent plane at $z$
to the quadric through $x$ and $z$. In a Pl\"ucker chart the first
coordinates transverse to the Grassmannian are two-by-two minors.
For our family these are minors of Clifford multiplication. They
recover the projection of the symmetric tensor to an eight-dimensional
quotient of $T_xX$. The quotient varies with $z$ and ten particular
quotients suffice to recover the tensor.

The codimension-one problem on the Cayley plane was treated in
\cite{BFM}. A related rigidity question concerns subvarieties in a
prescribed Schubert class \cite{Hong}. Here even the existence of
leaves is a conclusion. The argument starts from a global section
satisfying the pointwise Pl\"ucker equations.

Sections~\ref{rep}--\ref{rigid} prove Theorem~\ref{main}.
Appendix~\ref{modules} treats scalar multiplication and first
relations for twisted forms on the two exceptional cominuscule
varieties. Appendix~\ref{tables} gives the numerical data.

\section{The first twist of eight-forms}\label{rep}
We work over $\C$. For this section and the appendices let $X=G/P_i$
be either $E_6/P_1$ or $E_7/P_7$, with $G$ simply connected. Their
dimensions are $16$ and $27$, and their canonical bundles are
$L^{-12}$ and $L^{-18}$, respectively. We number the nodes along
$1$--$3$--$4$--$5$--$6$ with $2$ attached to $4$, adding $7$ at
$6$ for $E_7$. Write $\alpha_j,\w_j$ for the simple roots and
fundamental weights and $\rho=\sum_j\w_j$. The coordinates of a weight
are its Dynkin labels.

Take the positive Borel in $P_i$. For a Levi-dominant label $\lambda$
write $E_\lambda$ for the bundle associated to the dual of the
irreducible Levi module of highest weight $\lambda$, extended
trivially across the unipotent radical. Thus $E_{m\w_i}=L^m$.
If $V_\eta$ is the irreducible $G$-module of highest weight $\eta$,
Bott's theorem \cite{Bott} reads
\begin{equation}\label{bott}
 H^q(X,E_\lambda)=
 \begin{cases}
 V_{s(\lambda+\rho)-\rho}^*,&
 \lambda+\rho\text{ regular},\quad q=\ell(s),\\
 0,&\text{otherwise},
 \end{cases}
\end{equation}
where in the regular case $s(\lambda+\rho)$ is dominant.

Let $W_L$ denote the Weyl group of the Levi and let
$\lev=\{w\in W:w^{-1}\alpha_j>0\text{ for }j\ne i\}$ be the
minimal representatives of $W_L\backslash W$. The nilradical is
abelian and the unipotent radical acts trivially on the cotangent
representation. Kostant's theorem \cite{Kostant} therefore gives
a direct sum of bundles
\begin{equation}\label{kost}
 \Om_X^p=\bigoplus_{\substack{w\in\lev\\\ell(w)=p}} E_{\lambda_w},
 \qquad \lambda_w=w\rho-\rho.
\end{equation}
See also \cite[Section~3]{MS}, \cite{Snow} and \cite{BKM}.
All labels of $\lambda_w$ away from $i$ are nonnegative. Set
\begin{equation}\label{threshold}
 a_w=-\lambda_{w,i},\qquad \nu_w=\lambda_w+a_w\w_i.
\end{equation}
By \eqref{bott}, $H^0(X,E_{\lambda_w}(m))$ is zero for $m<a_w$
and is $V_{\lambda_w+m\w_i}^*$ for $m\ge a_w$.

We now specialize to $E_6/P_1$. A word $j_1\ldots j_8$ denotes
$s_{j_1}\cdots s_{j_8}$ with the rightmost reflection acting first.
The length-eight terms of \eqref{kost} are
\[
\begin{array}{cl r}
\toprule
 w & \lambda_w & \operatorname{rank} E_{\lambda_w}\\
\midrule
 13425431 & -8\w_1+4\w_6 &660\\
 13425465 & -9\w_1+2\w_4 &4125\\
 13425436 & -9\w_1+\w_2+\w_3+2\w_6 &8085\\
\bottomrule
\end{array}
\]
For a direct check start from the all-ones label of $\rho$. At each
step negate the chosen label and add its old value to each neighbour.
Subtracting $\rho$ gives the three displayed weights. Levi dominance
puts the words in $\lev$. In each case the coefficient of $\alpha_1$
in $\rho-w\rho$ is eight. This difference is the sum of the positive
roots taken negative by $w^{-1}$. Each contributes at most one to
that coefficient since $\alpha_1$ is cominuscule, so all three words
are reduced. The Levi Weyl dimensions in the last column add to
$\binom{16}{8}=12870$, proving completeness.

Only the first summand contributes at twist eight. The opposition
involution of $E_6$ exchanges nodes $1$ and $6$, whence
\begin{equation}\label{eight}
 H^0(X,\Om_X^8(m))=0\quad(m<8),\qquad
 H=V_{4\w_6}^*\simeq V_{4\w_1}.
\end{equation}

\begin{remark}
In the $p=8$ row of Table~2 of \cite[arXiv version 2]{BKM} the
coefficient of $\w_6$ in the weight with both $\w_2$ and $\w_3$
is printed as $6$. One can check the value $2$ independently of the
word calculation. Pairing the first row
$(4/3,1,5/3,2,4/3,2/3)$ of the inverse Cartan matrix with
$-9\w_1+\w_2+\w_3+c\w_6$ gives $-8$ exactly for $c=2$.
This entry does not affect \eqref{eight}.
\end{remark}

\section{The family of centres}\label{centres}
For the rest of the main text $X=E_6/P_1$. Let $X'=G/P_6$ be the
closed orbit in the dual projective space of the minimal embedding.
The projective dual hypersurface contains $X'$ as a proper subset.
Both projections of the incidence variety
\[
 X\longleftarrow G/(P_1\cap P_6)\longrightarrow X'
\]
have smooth quadric fibres of dimension eight. Write $Q_y\subset X$
for the quadric indexed by $y\in X'$ and $Q'_x\subset X'$ for the
quadrics through $x$. For general $x,z\in X$, the intersection
$Q'_x\cap Q'_z$ consists of one point $y(x,z)$. In particular
\[
 \pi_x(z)=y(x,z)=\pi_z(x).
\]
We use the description of double projection in
\cite[Sections~3.1, 3.4 and Proposition~4.3]{IM}. The map $\pi_x$ is
linear projection from the embedded tangent space at $x$ with
image identified with $Q'_x$. The closure of its general fibre
over $y$ is $Q_y$.

\begin{proposition}\label{family}
The lines $[\sigma_x]$ form the closed orbit $Y\subset\PP H$ and
$Y\subset F$ scheme-theoretically. For a general pair $(x,z)$ and
$y=y(x,z)$ one has
\begin{equation}\label{kernels}
 \ker \sigma_x(z)=T_zQ_y,\qquad \ker(d_x\pi_z)=T_xQ_y.
\end{equation}
Here the kernel of a form is the kernel of contraction.
\end{proposition}
\begin{proof}
We recall the construction of \cite[Proposition~5.8]{BKM}.
The projection is given by independent sections of $L$. If these
had a common divisorial component, subtracting it would leave at
most one independent section, since $\Pic(X)=\Z[L]$. Thus the
domain of projection has complement of codimension at least two,
and $\pi_x^*\OO_{Q'_x}(1)=L$ on that domain.

Pull back a generator of $K_{Q'_x}(8)\simeq\OO_{Q'_x}$ by the
differential of $\pi_x$. Generic smoothness gives a nonzero form
with kernel tangent to the general fibre. It extends uniquely to
$\sigma_x\in H$ by normality and local freeness. A divisorial zero
would contradict \eqref{eight}. This gives the first equality in
\eqref{kernels}. Interchanging $x$ and $z$ gives the second, and
induces an isomorphism $T_xX/T_xQ_y\simeq T_yQ'_z$.

Incidence is equivariant and the twisted volume form is unique up
to a scalar. Hence $P_1$ fixes the line attached to the base point.
By \eqref{eight} the unique Borel-fixed line in $\PP H$ is the
highest-weight line and its stabilizer is exactly $P_1$. The orbit
map identifies $X$ with $Y$ and pulls back $\OO_{\PP H}(1)$ to $L^4$.
The resulting linear system is complete since $Y$ spans $\PP H$
and $H^*\simeq H^0(X,L^4)$.

To describe the scheme structure, trivialize the twist locally and
let $\xi$ vary through exterior seven-vectors. The equations are
\begin{equation}\label{eqs}
 (\iota_\xi\sigma)\wedge\sigma=0,\qquad
 (\iota_\xi\sigma)\wedge d\sigma=0.
\end{equation}
The first family consists of the Pl\"ucker relations defining $D$.
Both families together define $F$. If the representative $\sigma$
is multiplied by a unit, the additional term in the second family
is a one-form wedged with a multiple of the first equation, up to
sign. The joint ideal is therefore intrinsic. The pullbacks above
satisfy both families on a dense open set, hence everywhere.
Their coefficients vanish on the reduced orbit $Y$, proving the
claimed inclusion of schemes.
\end{proof}

For any $[\sigma]\in D$, the zero set of $\sigma$ has codimension at
least two by \eqref{eight}. Off it the kernel defines a distribution
of rank eight. The kernel sheaf is saturated since the quotient
embeds in a vector bundle. Its normal determinant agrees there with
$L^8$ and hence has reflexive extension $L^8$ on $X$. The second
family in \eqref{eqs} is the Frobenius condition on this open set.
Conversely, taking the determinant of the normal map of a saturated
foliation with normal determinant $L^8$ gives the defining form.

\section{Tangent planes to octonionic lines}\label{spin}
Fix $z\in X$. Deleting node $1$ leaves a diagram of type $D_5$
with vector node $6$. The semisimple Levi group $\Spin(10)$ acts on
$S=T_zX$ by a half-spin representation. It identifies $Q'_z$ with
the isotropic lines in the ten-dimensional vector representation $W$
\cite[Sections~3.1, 3.4]{IM}. Choose a polarization $W=U\oplus U^*$,
$\dim U=5$, for which $S=\bigwedge^{\ev}U$. We suppress the central character. On the full
exterior algebra Clifford multiplication is given by
\[
 c(u+\alpha)s=u\wedge s+\iota_\alpha s,\qquad
 c(u+\alpha)^2=\alpha(u)\,\mathrm{id}
\]
as in \cite[Section~3.2]{Hitchin}.

\begin{lemma}\label{cliff}
For $y=[e]\in Q'_z$ one has $T_zQ_y=K_e:=\ker(c(e)|_S)$.
In suitable coordinates the differential at $[e]$ of
$\kappa_z\colon Q'_z\to\Gr(8,S)$, $y\mapsto T_zQ_y$, is
\begin{equation}\label{A}
 A\colon B\oplus B^*\longrightarrow
 \Hom\bigl(\textstyle\bigwedge^{\ev}B,\bigwedge^{\od}B\bigr),
 \qquad b\longmapsto c(b),\qquad \dim B=4.
\end{equation}
\end{lemma}
\begin{proof}
Write $U=B\oplus\C t$ and take $e=t^*$. With
$S_0=\bigwedge^{\ev}B$ and $S_1=\bigwedge^{\od}B$ we have
$S=S_0\oplus t\wedge S_1$ and $K_e=S_0$.
The stabilizer of $[e]$ preserves $T_zQ_y$ by incidence.
Its Levi contains $\Spin(B\oplus B^*)$, under which the two summands
are inequivalent irreducible eight-dimensional modules. Hence
$T_zQ_y$ must be one of them. For $b\in B\oplus B^*$ the Lie
algebra elements represented up to scalar by $c(e)c(b)$ stabilize
$[e]$. They kill $S_0$ and send $t\wedge r$ to $-c(b)r$.
For nonisotropic $b$ the latter map is invertible onto $S_0$.
Only $S_0$ can be invariant under the stabilizer. Equivariance
gives the assertion at every isotropic line.

In the chart $b=u+\alpha\mapsto[e+b-\alpha(u)t]$ a vector
$s+t\wedge r$ belongs to the kernel precisely when
\[
 r+c(b)s=0,\qquad -c(b)r-\alpha(u)s=0.
\]
The second equation follows from the first by the Clifford identity.
Thus the plane is the graph of $-c(b)$. Identifying the quotient by
the negative of the second projection gives \eqref{A}.
\end{proof}

\begin{lemma}\label{minors}
The two-by-two minors of $A(b)$ span all quadratic forms on
$B\oplus B^*$. Equivalently, the linear map on $\Sym^2(B\oplus B^*)$
obtained by polarizing $b\mapsto\bigwedge^2 A(b)$ is injective.
\end{lemma}
\begin{proof}
Choose a basis $e_1,\dots,e_4$ of $B$, put
$v_B=e_1\wedge\cdots\wedge e_4$, and write
$b=\sum_i(u_i e_i+\alpha_i e_i^*)$. In the exterior monomial bases
the column indexed by $1$ has only degree-one entries $u_i$.
The column indexed by $v_B$ has only degree-three entries
$\pm\alpha_j$. These two columns give every $u_i\alpha_j$ up to sign.

For $u_i u_j$, choose distinct $k,l$ different from $j$. Take
columns $1,e_k\wedge e_l$ and rows $e_i,e_j\wedge e_k\wedge e_l$.
The lower left entry vanishes and the diagonal is $u_i,\pm u_j$.
For $\alpha_i\alpha_j$ choose $k\ne j$, columns $v_B,e_j\wedge e_k$
and rows $\iota_{e_i^*}v_B,e_k$. Again the lower left entry is zero,
with diagonal $\pm\alpha_i,\pm\alpha_j$. Both choices allow $i=j$,
accounting for all $10+16+10=36$ monomials.
\end{proof}

\begin{lemma}\label{cover}
Fix the centre $x$ and set $T=T_xX$. If $q\in\Sym^2 T$ maps to
zero in $\Sym^2(T/T_xQ_y)$ for a dense set of $y\in Q'_x$, then $q=0$.
\end{lemma}
\begin{proof}
The images of $q$ form a section of the symmetric square of the
universal quotient pulled back along $\kappa_x$. Its zero set is
closed, so we can test the ten isotropic lines spanned by the five
basis vectors of $U$ and their duals.

In the even exterior model, wedging by a basis vector kills the
monomials containing its index. Contraction by the dual kills the
monomials omitting it. Each quotient therefore keeps one of these
two complementary lists of monomials. A basis element of $\Sym^2T$
corresponds to an unordered pair of even subsets of a five-element
set, possibly equal. The subsets agree at some index, since the
complement of an even subset has odd cardinality. One of the two
quotients at that index keeps both monomials. Their product retains
its original coefficient in the quotient basis, so the coefficient
is zero.
\end{proof}

\section{The second derivative of the orbit}\label{rigid}
Let $S=K\oplus J$ be a sum of two eight-planes. In the chart of
$\Gr(8,S)$ consisting of graphs over $K$ we use the Pl\"ucker lift
\[
 P(M)=\bigwedge_{j=1}^8(k_j+Mk_j),\qquad M\in\Hom(K,J),
\]
where $k_1,\ldots,k_8$ is a basis of $K$. Write $\operatorname{pr}_r$
for projection to $\bigwedge^{8-r}K\otimes\bigwedge^rJ$.
The coordinates of $\operatorname{pr}_r P(M)$ are signed minors of
size $r$. The chart on the cone also allows a nonzero scalar multiple
of $P(M)$. Differentiating in the scalar and the entries of $M$
shows that the tangent space at $P(0)$ is precisely the sum of the
components for $r=0,1$.

\begin{lemma}\label{jet}
Let $M(s)$ and $h(s)$ be regular near the origin of a vector space
$T$, with $M(0)=0$ and $h(0)\ne0$. Put $B_2(M)=\operatorname{pr}_2 P(M)$.
For $q\in\Sym^2T$ one has
\[
 \operatorname{pr}_2 d_0^2\bigl(h(s)P(M(s))\bigr)(q)
 =2h(0)B_2^{\rm pol}\bigl(\Sym^2(d_0M)(q)\bigr).
\]
\end{lemma}
\begin{proof}
Use the convention
$B_2^{\rm pol}(u,v)=(B_2(u+v)-B_2(u)-B_2(v))/2$.
Every coordinate of $B_2$ is quadratic. Modulo the cube of the
maximal ideal at the origin,
$h(s)B_2(M(s))=h(0)B_2(d_0M(s))$.
The Hessian of this quadratic term gives the formula.
\end{proof}

\subsection*{The grading at a centre}
Take the base point $x$ fixed by $P_1$ and a highest-weight vector
$v=\sigma_x\in H$. Let $\alpha_j(Z)=\delta_{1j}$ define the grading
element. Since node $1$ is cominuscule,
\[
 \g=\g_{-1}\oplus\g_0\oplus\g_1,\qquad
 \mathfrak p_1=\g_0\oplus\g_1,\qquad T=\g_{-1}\simeq T_xX.
\]
The space $T$ is abelian. Write $H_j$ for the eigenspace of $Z$ of
eigenvalue $(4\w_1)(Z)-j$. The semisimple Levi and $\g_1$ kill $v$,
so the Poincar\'e--Birkhoff--Witt theorem gives
\begin{equation}\label{grading}
 H=\bigoplus_{j\ge0}H_j,\qquad H_0=\C v,\qquad
 H_j=\operatorname{span}\{u_1\cdots u_jv:u_i\in T\}.
\end{equation}
The tangent space at $v$ to the cone over $Y$ is $H_0\oplus H_1$.
Since $P_1$ stabilizes $[v]$, $\dim H_1=16$.

On the opposite big cell write $x_s=\exp(s)x$ and lift its orbit
by $f(s)=\exp(s)v$ for $s\in T$. The exponential is polynomial in
this representation. Commutativity gives $d_0^2 f(u\cdot w)=uwv$,
so \eqref{grading} identifies $\im(d_0^2 f)$ with $H_2$.

\begin{proposition}\label{test}
Let $\D$ be the affine cone defined by the evaluation quadrics.
If $q\in\Sym^2 T$ and $d_0^2 f(q)\in T_v\D$, then $q=0$.
In particular, $T_v\D\cap H_2=0$.
\end{proposition}
\begin{proof}
Choose a general $z$ with $v(z)\ne0$ and set $y=\pi_z(x)$.
We keep $z$ fixed throughout the differentiation. The conditions
on a general pair in Proposition~\ref{family} hold for this fixed
$x$ and general $z$ by diagonal equivariance and transitivity on
the first factor.

\smallskip\noindent\emph{Evaluation at one point.}
Put $S=T_zX$. The canonical identification
\[
 \bigwedge^8 S^*\otimes L_z^8
 \simeq\bigwedge^8 S\otimes\det(S^*)\otimes L_z^8
\]
and a trivialization of the last two lines give a linear evaluation
map $E_z\colon H\to\bigwedge^8 S$. A nonzero decomposable form
maps to a Pl\"ucker vector of its kernel. In particular $E_z(v)$
represents $K=T_zQ_y$. The definition of $\D$ implies that
$E_z(T_v\D)$ lies in the tangent space to the Grassmannian cone
at $E_z(v)$. Choose a complement $J$ of $K$. Since evaluation is
linear, the tangent assumption gives
\begin{equation}\label{van2}
 0=\operatorname{pr}_2 E_z\bigl(d_0^2 f(q)\bigr)
   =\operatorname{pr}_2 d_0^2(E_z\circ f)(q).
\end{equation}

\smallskip\noindent\emph{Changing the centre.}
Near $s=0$ the projective class of $E_z(f(s))$ is the Pl\"ucker
image of
\[
 s\longmapsto x_s\longmapsto\pi_z(x_s)
      \longmapsto\kappa_z\bigl(\pi_z(x_s)\bigr).
\]
Indeed the form with centre $x_s$ has kernel at $z$ tangent to the
quadric through $x_s$ and $z$, by \eqref{kernels}. The maps are
regular near zero and the equality holds on the general incidence
locus, hence as germs. In the graph chart we can therefore write
$E_z(f(s))=h(s)P(M(s))$, with $M(0)=0$. The coefficient of
$k_1\wedge\cdots\wedge k_8$ is $h(s)$ and is nonzero at zero.
The tangent identification $T\simeq T_xX$ is the derivative of
$s\mapsto x_s$. Lemma~\ref{cliff} gives
\[
                 d_0 M=A\circ d_x\pi_z
\]
in the coordinates of \eqref{A}. Applying Lemma~\ref{jet} to
\eqref{van2} and cancelling $2h(0)$ shows that every polarized
minor of $A$ vanishes on $\Sym^2(d_x\pi_z)(q)$. By
Lemma~\ref{minors}, $\Sym^2(d_x\pi_z)(q)=0$.

\smallskip\noindent\emph{Varying the evaluation point.}
By \eqref{kernels} this says exactly that $q$ maps to zero in
$\Sym^2(T/T_xQ_y)$. We may now vary $z$. Since $\pi_x$ is dominant,
the points $y=\pi_x(z)$ so obtained are dense in $Q'_x$.
Lemma~\ref{cover} gives $q=0$. Finally $d_0^2 f$ surjects onto $H_2$,
which proves the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Set $A_v=T_v\D$. The group $P_1$ preserves $\D$ and the line
$\C v$. Tangent spaces to a cone at nonzero multiples of $v$ agree
as linear subspaces, so $A_v$ is $P_1$-stable. It is graded by $Z$
and stable under $\g_1$. It contains $H_0\oplus H_1$ by
Proposition~\ref{family} and meets $H_2$ trivially by
Proposition~\ref{test}.

Suppose $j>2$ is the least index with $A_v\cap H_j\ne0$.
Then $\g_1$ kills this intersection since it lowers the index by
one. A highest-weight vector for the semisimple Levi in the
intersection is killed by all positive root spaces of $\g$. Each
such space lies either in the positive Levi or in $\g_1$.
Irreducibility forces this vector to belong to $\C v$, a
contradiction. We have proved
\[
       T_v\D=\C v\oplus\g_{-1}v,\qquad \dim T_{[v]}D=16.
\]

Every nonempty closed $G$-invariant subset of $\PP H$ contains $Y$.
In fact the translates of any nonzero vector span $H$, so some
translate has nonzero highest-weight coordinate. Taking a limit
along a strictly dominant one-parameter subgroup gives $[v]$.
Connectedness of $G$ makes every component of $D_{\rm red}$
invariant. Thus all components contain $Y$.

At $[v]$ the local dimension of $D$ is at least $16$ by the inclusion
of $Y$, and its embedding dimension is $16$. Hence the local ring
is regular of dimension $16$. Each component contains the
$16$-dimensional closed orbit and passes through $[v]$, so each
equals $Y$. Transitivity now gives regularity at every closed point
of $D$. It follows that $D$ is reduced and $D=Y$. The inclusions
$Y\subset F\subset D$ yield $F=Y$ as well. The orbit embedding
gives uniqueness of the centre.
\end{proof}

\begin{corollary}
Every first-order deformation in $D$ of a pointwise decomposable
section up to scale comes from a unique tangent vector at its
centre and extends locally to an algebraic family.
\end{corollary}
\begin{proof}
Differentiate the isomorphism $X\simeq D$. At the base point the
curves $t\mapsto\exp(tu)x$ realize all $u\in T_xX$. Translate these
curves to obtain the assertion at every centre.
\end{proof}

\clearpage
\appendix
\section{Generators and first relations for twisted forms}\label{modules}
We return to both varieties of Section~\ref{rep}. The first nonzero
twist can miss entire summands of the graded section module. For
instance, at twist eight on the Cayley plane only the first of
the three rows in Section~\ref{rep} contributes. Both remaining
rows first contribute at twist nine.

\subsection{Multiplication by sections of line bundles}
Set
\[
 R=\bigoplus_{k\ge0}H^0(X,L^k),\qquad
 M_p=\bigoplus_{m\ge0}H^0(X,\Om_X^p(m)),\qquad
 R_+=\bigoplus_{k>0}R_k.
\]
For $m\in\Z$ and $k\ge1$ write $\mu_{p,m,k}$ for multiplication
from $H^0(X,\Om_X^p(m))\otimes R_k$ to $H^0(X,\Om_X^p(m+k))$.
In sums indexed by $w$ we take $w\in\lev$ of length $p$.

\begin{theorem}\label{mult}
For $0\le p\le\dim X$,
\[
 \coker\mu_{p,m,k}\simeq
 \bigoplus_{m<a_w\le m+k} V_{\lambda_w+(m+k)\w_i}^*,
 \qquad
 (M_p/R_+M_p)_m\simeq\bigoplus_{a_w=m} V_{\nu_w}^*.
\]
Thus each $w$ contributes one irreducible generator space in degree
$a_w$. Its contribution to the number of homogeneous generators in
that degree is $\dim V_{\nu_w}$.
\end{theorem}
\begin{proof}
Multiplication preserves the direct sum \eqref{kost}. In the
$w$-summand the source vanishes for $m<a_w$, and the target
appears exactly when $m+k\ge a_w$. If $m\ge a_w$, take nonzero
sections of $E_{\lambda_w}(m)$ and $L^k$. Their nonvanishing loci
meet by irreducibility of $X$. The multiplication map is therefore
nonzero and its target is irreducible, so it is onto.
This proves the first formula.

The same argument for line bundles shows that $R$ is generated by
$R_1$. Hence in positive degree $m$ the subspace $(R_+M_p)_m$
is the image of $\mu_{p,m-1,1}$. At degree zero only $p=0$
contributes. This proves the second formula. Lifting a basis of the
quotient gives a minimal homogeneous generating set by induction
on degree.
\end{proof}

In particular the first nonzero twist is $\ell_X(p)=\min_w a_w$
and the largest generator degree is $g_X(p)=\max_w a_w$.
For $m\ge g_X(p)$ multiplication by $R_1$ is onto, and for
$g_X(p)>0$ it fails at $m=g_X(p)-1$. At any earlier twist the
criterion is whether the next degree is among the $a_w$.

\subsection{Relations in one Cartan module}
Write $\w=\w_i$. For the next proposition we allow arbitrary dominant
weights $\nu,\w$ of a complex semisimple group. Use Cartan
multiplication on the graded ring and module
\[
 R=\bigoplus_{d\ge0} V_{d\w}^*,\qquad
 C_\nu=\bigoplus_{d\ge0} V_{\nu+d\w}^*,\qquad
 Q_\nu=\ker(V_\w^*\otimes V_\nu^*\longrightarrow V_{\nu+\w}^*).
\]
We normalize the maps compatibly by multiplication of highest-weight
functions. Put $R(-a)_m=R_{m-a}$ with $R_j=0$ for $j<0$.
We give the module version of the quadratic Cartan relations
\cite{LT,GKR} to specify how the degree-one kernel generates the
relations in every degree.

\begin{proposition}\label{cartan}
The inclusion of $Q_\nu$ in $R_1\otimes V_\nu^*$ induces a minimal
graded presentation
\begin{equation}\label{pres}
 R(-1)\otimes Q_\nu\longrightarrow R\otimes V_\nu^*
 \longrightarrow C_\nu\longrightarrow 0 .
\end{equation}
\end{proposition}
\begin{proof}
Let $U=V_\nu$ and $V=V_\w$. For $d\ge1$ denote by $J_d$ the
image of $R_{d-1}\otimes Q_\nu$ in $R_d\otimes U^*$.
We compute its annihilator inside $U\otimes V_{d\w}$.

Embed $V_{d\w}$ in $V^{\otimes d}$ as the Cartan component. Its
highest-weight tensor is symmetric, so the entire component lies
in $\Sym^d V$. Dualizing $R_{d-1}\otimes R_1\to R_d$ singles out
one copy of $V$ via $V_{d\w}\subset V_{(d-1)\w}\otimes V$.
An element $t$ annihilates $J_d$ precisely when its $U$ and selected
$V$ factors lie in the Cartan component $V_{\nu+\w}$. By symmetry
this holds for each choice of a $V$ factor.

Normalize the Casimir to act on $V_\eta$ by
$c(\eta)=(\eta,\eta+2\rho)$. For dominant weights $\eta<\sigma$
in root order,
\[
 c(\sigma)-c(\eta)=(\sigma-\eta,\sigma+\eta+2\rho)>0,
\]
since each simple root pairs positively with $\sigma+\eta+2\rho$.
Consequently the top Casimir eigenspace in a tensor product of
irreducibles is its unique Cartan component.

Let $T_{0j}$ be the interaction term for $U$ and the $j$th copy
of $V$, so that the Casimir of this pair is
$c(\nu)+c(\w)+2T_{0j}$. The pairwise conditions give
$T_{0j}t=(\nu,\w)t$. On $U\otimes V_{d\w}$ the total Casimir
therefore acts on $t$ by
\[
 c(\nu)+c(d\w)+2d(\nu,\w)=c(\nu+d\w).
\]
Thus $t\in V_{\nu+d\w}$. Conversely this component satisfies all
pairwise conditions since the highest-weight tensor does and the
conditions are invariant. We obtain $J_d^\perp=V_{\nu+d\w}$,
so $J_d$ is the full multiplication kernel. There is no kernel in
degree zero, and the degree-one kernel is $Q_\nu$. This proves
exactness and minimality in \eqref{pres}.
\end{proof}

\subsection{The exceptional cases}
For $E_6/P_1$ and $E_7/P_7$ the weight $\w$ is minuscule. Define
\[
 D(\nu)=\{\gamma\in W\w:\nu+\gamma\ \text{dominant},\ \gamma\ne\w\}.
\]
The minuscule tensor rule \cite[Corollary~30.7]{Etingof} yields
$Q_\nu=\bigoplus_{\gamma\in D(\nu)} V_{\nu+\gamma}^*$.
Indeed, multiplying the alternant for $\nu+\rho$ by the orbit
character of $\w$ and reindexing gives a sum of alternants for
$\nu+\gamma+\rho$. A negative Dynkin label of $\nu+\gamma$ must
be $-1$. Such a term is singular after the shift and vanishes.
The remaining highest weights are distinct, each with multiplicity
one. Removing the Cartan component gives the formula.

\begin{theorem}\label{presentation}
There is a minimal graded equivariant presentation over $R$
\[
 \bigoplus_w\ \bigoplus_{\gamma\in D(\nu_w)}
 R(-a_w-1)\otimes V_{\nu_w+\gamma}^*
 \longrightarrow
 \bigoplus_w R(-a_w)\otimes V_{\nu_w}^*
 \longrightarrow M_p\longrightarrow 0.
\]
On each block the first map extends the inclusion of the
non-Cartan summands by $R$-linearity. In particular,
\[
 \Tor_1^R(M_p,\C)_m=
 \bigoplus_{a_w+1=m}\ \bigoplus_{\gamma\in D(\nu_w)}
 V_{\nu_w+\gamma}^* .
\]
\end{theorem}
\begin{proof}
Taking sections of \eqref{kost} in all twists gives
$M_p=\bigoplus_w C_{\nu_w}(-a_w)$ as graded $R$-modules.
Indeed, every multiplication in an occupied block is a nonzero
map onto the multiplicity-one Cartan component by
Theorem~\ref{mult}. Identifying the targets via multiplication
from the generating degree makes the identifications compatible
by associativity. Now apply Proposition~\ref{cartan} separately
to each block. The targets are distinct direct summands even when
their shifts agree.
\end{proof}

The presentation concerns the section ring $R$. It asserts neither
injectivity of the first arrow nor finite projective dimension.
Higher syzygies over $R$, syzygies over $\Sym H^0(X,L)$ and cup
products on flag varieties (see e.g.\ \cite{DR}) are separate
questions.

\subsection{Two examples}\label{example}
For eight-forms on $E_6/P_1$ put
$\nu_A=4\w_6$, $\nu_B=2\w_4$, $\nu_C=\w_2+\w_3+2\w_6$.
The three generating degrees are $8,9,9$. The two free modules
in the presentation are
\begin{align*}
 F_{0,8}&=R(-8)\otimes V_{\nu_A}^*
 \oplus R(-9)\otimes(V_{\nu_B}^*\oplus V_{\nu_C}^*),\\
 F_{1,8}&=R(-9)\otimes Q_{\nu_A}
 \oplus R(-10)\otimes(Q_{\nu_B}\oplus Q_{\nu_C}).
\end{align*}
The map $\mu_{8,8,1}$ has image $V_{\w_1+4\w_6}^*$ of dimension
$371800$ and cokernel $V_{\nu_B}^*\oplus V_{\nu_C}^*$ of dimension
$1337050+2977975=4315025$. Its source has dimension
$27\cdot19305=521235$. Its kernel is
$Q_{\nu_A}=V_{3\w_6}^*\oplus V_{\w_2+3\w_6}^*$, of dimension
$3003+146432=149435$. The remaining two relation spaces have
dimensions $18181449$ and $42945903$. Thus the first two rows of
the graded Betti table, zero outside the displayed degrees, are
\[
\begin{array}{c r r r}
\toprule &m=8&m=9&m=10\\\midrule
 \beta_{0,m}&19305&4315025&0\\
 \beta_{1,m}&0&149435&61127352\\
\bottomrule
\end{array}
\]
Multiplication by $R_1$ is onto from degree nine onwards.

For fifteen-forms on $E_7/P_7$ the three bundle weights are
\[
 3\w_3-14\w_7,\quad
 \w_1+\w_3+\w_5+\w_6-15\w_7,\quad
 \w_4+3\w_6-16\w_7 .
\]
At $m=14,15$ the respective cokernels of $\mu_{15,m,1}$ are
$V_{\w_1+\w_3+\w_5+\w_6}^*$ and $V_{\w_4+3\w_6}^*$.
All these maps are onto for $m\ge16$.

\subsection{Cohomology at arbitrary twists}
Let $B_i$ consist of the positive roots with marked coefficient
one. These are all the positive roots outside the Levi, since the
marked node is cominuscule. Define the multiset
\[
 C_w=\{-\langle\lambda_w+\rho,\beta^\vee\rangle:\beta\in B_i\}.
\]
\begin{proposition}\label{walls}
For $m\in\Z$, $E_{\lambda_w}(m)$ is acyclic exactly when $m\in C_w$.
Otherwise its only nonzero cohomology group has degree
$q_w(m)=\#\{c\in C_w:m<c\}$, counting multiplicities, and is given by
\eqref{bott}. Moreover $\max C_w=a_w-1$.
\end{proposition}
\begin{proof}
Every shifted Levi pairing stays positive. A complementary pairing
is $m-c$ for the corresponding $c\in C_w$. Thus a zero pairing
detects singularity and, in the regular case, the number of negative
pairings counts the walls crossed on the way to the dominant chamber.
Apply \eqref{bott}. For $\beta=\alpha_i+\sum_{j\ne i} n_j\alpha_j$
the simply laced hypothesis gives
$c=a_w-1-\sum_{j\ne i}n_j(\lambda_{w,j}+1)\le a_w-1$.
The root $\alpha_i$ attains equality.
\end{proof}

Dimensions follow from
$\dim V_\eta=\prod_{\beta>0}\langle\eta+\rho,\beta^\vee\rangle/
\langle\rho,\beta^\vee\rangle$.
For $N=\dim X$, Serre duality and
$(\Om_X^p)^*\otimes K_X\simeq\Om_X^{N-p}$ give
\[
 H^q(X,\Om_X^p(m))^*\simeq H^{N-q}(X,\Om_X^{N-p}(-m)).
\]

\clearpage
\section{Numerical data and checks}\label{tables}
Each row in the tables below records a summand of $\Om_X^p$.
The integer $a$ is its generating twist and the tuple is the label
$\nu$ before dualization. The bundle weight is $\nu-a\w_i$.
Reading the $a$ column for fixed $p$ gives the full list of generator
degrees with one entry per irreducible summand. Its minimum is
$\ell_X(p)$ and its maximum is $g_X(p)$. The last columns give the
relation degree, the number $r=|D(\nu)|$ of irreducible summands
of $Q_\nu$, and its dimension. When $r=0$ the block is free.
The largest generating twists in the two tables are $12$ and $18$.

\subsection*{How to reproduce the tables}
Starting at $\w_i$, reflect at simple roots whose current Dynkin
label is positive. A breadth-first traversal records a shortest
path for each orbit weight. Every nondominant weight can be raised
by reflecting a negative label. Reversing such a path proves that
the traversal exhausts the orbit. The stabilizer of $\w_i$ is $W_L$,
so inverting the minimal representatives of $W/W_L$ gives the
representatives in \eqref{kost}. Apply \eqref{threshold} and the
Weyl formula, then use the full minuscule orbit in
Theorem~\ref{presentation} for each $\nu$.

For $E_6$ and $E_7$ there are respectively $36$ and $63$ positive
roots, $16$ and $27$ complementary roots, and $27$ and $56$ bundle
summands. The relation counts sum to $142$ and $557$, with
repetitions in different blocks retained. The following checks
are useful for detecting errors in the choice of cosets or in the
duality convention. With $A_G$ the Cartan matrix, one has
\[
 (A_G^{-1}\lambda_w)_i=-p,\qquad
 \sum_{\ell(w)=p}\operatorname{rank} E_{\lambda_w}=\binom{N}{p},
 \qquad \dim Q_\nu+\dim V_{\nu+\w}=\dim V_\nu\dim V_\w.
\]
The first identity follows from the inversion roots of a minimal
representative, each of which has marked coefficient one.
At twist zero each length-$p$ term contributes the trivial
representation in degree $p$. Direct reflection in \eqref{bott}
agrees with Proposition~\ref{walls} and Serre duality throughout
$-14\le m\le14$ for $E_6/P_1$ and $-20\le m\le20$ for $E_7/P_7$.
These ranges give $493$ and $1148$ pairs $(p,m)$, respectively.

\paragraph{Supplementary calculations.}
The ancillary script \texttt{weights.py} generates all bundle weights,
critical twists and relation labels. The Lean~4 files contain checks of the tables and of the coordinate arguments in
Lemmas~\ref{minors} and~\ref{cover}. The latter test the signed
Clifford entries and the ten coordinate quotients in both spin
parities. The geometric identifications and the scheme-theoretic
argument in Theorem~\ref{main} are proved in the text.

\paragraph{Use of computational tools.}
OpenAI Codex assisted with literature searches, development and
exposition of the arguments, revision of the manuscript, and
preparation of the computations and Lean files.

\clearpage
\subsection*{The complex Cayley plane \boldmath$E_6/P_1$}
\begin{center}\footnotesize
\setlength{\tabcolsep}{5.8pt}\renewcommand{\arraystretch}{1.02}
\begin{tabular}{rrcrrrr}
\toprule
$p$ & $a$ & $\nu$ & $\dim V_\nu$ & $a+1$ & $r$ & $\dim Q_\nu$\\
\midrule
0 & 0 & $(0,0,0,0,0,0)$ & 1 & 1 & 0 & 0\\
1 & 2 & $(0,0,1,0,0,0)$ & 351 & 3 & 3 & 3653\\
2 & 3 & $(0,0,0,1,0,0)$ & 2925 & 4 & 4 & 27000\\
3 & 4 & $(0,1,0,0,1,0)$ & 17550 & 5 & 6 & 159354\\
4 & 5 & $(0,0,0,0,2,0)$ & 34398 & 6 & 3 & 328146\\
4 & 5 & $(0,2,0,0,0,1)$ & 46332 & 6 & 5 & 438789\\
5 & 6 & $(0,1,0,0,1,1)$ & 252252 & 7 & 9 & 2610036\\
5 & 6 & $(0,3,0,0,0,0)$ & 43758 & 7 & 2 & 440154\\
6 & 7 & $(0,0,0,1,0,2)$ & 494208 & 8 & 7 & 5741658\\
6 & 7 & $(0,2,0,0,1,0)$ & 393822 & 8 & 6 & 4389957\\
7 & 8 & $(0,0,1,0,0,3)$ & 579150 & 9 & 6 & 7857850\\
7 & 8 & $(0,1,0,1,0,1)$ & 1640925 & 9 & 10 & 20509775\\
8 & 8 & $(0,0,0,0,0,4)$ & 19305 & 9 & 2 & 149435\\
8 & 9 & $(0,0,0,2,0,0)$ & 1337050 & 10 & 4 & 18181449\\
8 & 9 & $(0,1,1,0,0,2)$ & 2977975 & 10 & 10 & 42945903\\
9 & 9 & $(0,1,0,0,0,3)$ & 146432 & 10 & 5 & 1393821\\
9 & 10 & $(0,0,1,1,0,1)$ & 5776056 & 11 & 11 & 89123112\\
10 & 10 & $(0,0,0,1,0,2)$ & 494208 & 11 & 7 & 5741658\\
10 & 11 & $(0,0,2,0,1,0)$ & 4582656 & 12 & 7 & 75947976\\
11 & 11 & $(0,0,1,0,1,1)$ & 967680 & 12 & 10 & 13612572\\
11 & 12 & $(0,0,3,0,0,0)$ & 1559376 & 13 & 3 & 27297648\\
12 & 11 & $(0,0,0,0,2,0)$ & 34398 & 12 & 3 & 328146\\
12 & 12 & $(0,0,2,0,0,1)$ & 600600 & 13 & 6 & 9468900\\
13 & 12 & $(0,0,1,0,1,0)$ & 70070 & 13 & 7 & 924210\\
14 & 12 & $(0,0,0,1,0,0)$ & 2925 & 13 & 4 & 27000\\
15 & 12 & $(0,1,0,0,0,0)$ & 78 & 13 & 2 & 378\\
16 & 12 & $(0,0,0,0,0,0)$ & 1 & 13 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
\subsection*{First relations for eight-forms}
The letters refer to the three blocks in Section~\ref{example}.
Each row gives one irreducible relation space before dualization.
The label $(0,0,1,1,0,1)$ occurs in both B and C.
\begin{center}
\small
\begin{tabular}{c c c r}
\toprule
Block & Degree & $\nu+\gamma$ & Dimension\\
\midrule
A & 9 & $(0,0,0,0,0,3)$ & 3003\\
A & 9 & $(0,1,0,0,0,3)$ & 146432\\
B & 10 & $(0,0,0,1,1,0)$ & 386100\\
B & 10 & $(0,0,1,1,0,1)$ & 5776056\\
B & 10 & $(0,1,0,1,1,0)$ & 10378368\\
B & 10 & $(1,1,0,1,0,0)$ & 1640925\\
C & 10 & $(0,0,0,1,0,2)$ & 494208\\
C & 10 & $(0,0,1,0,1,2)$ & 7757100\\
C & 10 & $(0,0,1,1,0,1)$ & 5776056\\
C & 10 & $(0,1,0,1,0,2)$ & 14017536\\
C & 10 & $(0,1,1,0,0,1)$ & 314496\\
C & 10 & $(0,2,0,0,0,2)$ & 459459\\
C & 10 & $(0,2,1,0,0,1)$ & 6243237\\
C & 10 & $(1,0,1,0,0,2)$ & 1123200\\
C & 10 & $(1,1,0,0,0,3)$ & 2559843\\
C & 10 & $(1,1,0,0,1,1)$ & 4200768\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\subsection*{The Freudenthal variety \boldmath$E_7/P_7$}
\begin{center}\footnotesize
\setlength{\tabcolsep}{5.8pt}\renewcommand{\arraystretch}{1.02}
\begin{tabular}{rrcrrrr}
\toprule
$p$ & $a$ & $\nu$ & $\dim V_\nu$ & $a+1$ & $r$ & $\dim Q_\nu$\\
\midrule
0 & 0 & $(0,0,0,0,0,0,0)$ & 1 & 1 & 0 & 0\\
1 & 2 & $(0,0,0,0,0,1,0)$ & 1539 & 3 & 4 & 35112\\
2 & 3 & $(0,0,0,0,1,0,0)$ & 27664 & 4 & 5 & 568841\\
3 & 4 & $(0,0,0,1,0,0,0)$ & 365750 & 5 & 6 & 7412944\\
4 & 5 & $(0,1,1,0,0,0,0)$ & 3792096 & 6 & 9 & 79564001\\
5 & 6 & $(0,0,2,0,0,0,0)$ & 13728792 & 7 & 4 & 306669120\\
5 & 6 & $(1,2,0,0,0,0,0)$ & 18372354 & 7 & 7 & 409114992\\
6 & 7 & $(0,3,0,0,0,0,0)$ & 32995248 & 8 & 3 & 784324541\\
6 & 7 & $(1,1,1,0,0,0,0)$ & 195102336 & 8 & 13 & 4693263036\\
7 & 8 & $(0,2,1,0,0,0,0)$ & 602350749 & 9 & 9 & 15522090584\\
7 & 8 & $(2,0,0,1,0,0,0)$ & 785674890 & 9 & 10 & 20593164592\\
8 & 9 & $(1,1,0,1,0,0,0)$ & 5311735000 & 10 & 15 & 148676524997\\
8 & 9 & $(3,0,0,0,1,0,0)$ & 2032316000 & 10 & 9 & 58764104476\\
9 & 10 & $(0,0,0,2,0,0,0)$ & 9183989815 & 11 & 6 & 275148149640\\
9 & 10 & $(2,1,0,0,1,0,0)$ & 21758991254 & 11 & 15 & 666855686224\\
9 & 10 & $(4,0,0,0,0,1,0)$ & 3243576336 & 11 & 8 & 105923906816\\
10 & 10 & $(5,0,0,0,0,0,0)$ & 85709988 & 11 & 2 & 1904666400\\
10 & 11 & $(1,0,0,1,1,0,0)$ & 91119240576 & 12 & 17 & 2961917090496\\
10 & 11 & $(3,1,0,0,0,1,0)$ & 47311913376 & 12 & 15 & 1619023491813\\
11 & 11 & $(4,1,0,0,0,0,0)$ & 1714199760 & 12 & 7 & 43151922086\\
11 & 12 & $(0,0,1,0,2,0,0)$ & 161356988520 & 13 & 11 & 5558825679552\\
11 & 12 & $(2,0,0,1,0,1,0)$ & 307474705902 & 13 & 18 & 11027304233232\\
12 & 12 & $(3,0,0,1,0,0,0)$ & 16349520330 & 13 & 10 & 462300013616\\
12 & 13 & $(0,0,0,0,3,0,0)$ & 122211210240 & 14 & 5 & 4418153484480\\
12 & 13 & $(1,0,1,0,1,1,0)$ & 1141686342720 & 14 & 23 & 42883943337213\\
13 & 13 & $(2,0,1,0,1,0,0)$ & 98632416960 & 14 & 15 & 3108145301010\\
13 & 14 & $(0,0,2,0,0,2,0)$ & 1201391878500 & 15 & 10 & 47396897094624\\
13 & 14 & $(1,0,0,0,2,1,0)$ & 1381013955000 & 15 & 15 & 53911768034880\\
14 & 14 & $(1,0,2,0,0,1,0)$ & 242825343750 & 15 & 14 & 8587869152016\\
14 & 14 & $(2,0,0,0,2,0,0)$ & 178242867792 & 15 & 9 & 6079328758272\\
14 & 15 & $(0,0,1,0,1,2,0)$ & 3786510663936 & 16 & 17 & 154444806807291\\
15 & 14 & $(0,0,3,0,0,0,0)$ & 7323895800 & 15 & 4 & 203139020448\\
15 & 15 & $(1,0,1,0,1,1,0)$ & 1141686342720 & 16 & 23 & 42883943337213\\
15 & 16 & $(0,0,0,1,0,3,0)$ & 3708329361165 & 17 & 12 & 156135833701848\\
16 & 15 & $(0,0,2,0,1,0,0)$ & 64141908480 & 16 & 11 & 2046917203695\\
16 & 16 & $(1,0,0,1,0,2,0)$ & 1808396164575 & 17 & 18 & 71864130297960\\
16 & 17 & $(0,1,0,0,0,4,0)$ & 2155707033480 & 18 & 9 & 93140072460435\\
17 & 16 & $(0,0,1,1,0,1,0)$ & 255999068325 & 17 & 18 & 9260303172120\\
17 & 17 & $(1,1,0,0,0,3,0)$ & 1530679550400 & 18 & 15 & 63391775582135\\
17 & 18 & $(0,0,0,0,0,5,0)$ & 561104814270 & 19 & 4 & 24765651390480\\
18 & 16 & $(0,0,0,2,0,0,0)$ & 9183989815 & 17 & 6 & 275148149640\\
18 & 17 & $(0,1,1,0,0,2,0)$ & 384944560000 & 18 & 17 & 14999526632090\\
18 & 18 & $(1,0,0,0,0,4,0)$ & 539884745400 & 19 & 8 & 23074313662400\\
19 & 17 & $(0,1,0,1,0,1,0)$ & 41230425600 & 18 & 17 & 1460383035475\\
19 & 18 & $(0,0,1,0,0,3,0)$ & 204501797500 & 19 & 10 & 8374514054192\\
20 & 17 & $(0,2,0,0,1,0,0)$ & 1700755056 & 18 & 9 & 50836178536\\
20 & 18 & $(0,0,0,1,0,2,0)$ & 39557939200 & 19 & 12 & 1527158796800\\
21 & 17 & $(0,3,0,0,0,0,0)$ & 32995248 & 18 & 3 & 784324541\\
21 & 18 & $(0,1,0,0,1,1,0)$ & 4260501784 & 19 & 15 & 151063863104\\
22 & 18 & $(0,0,0,0,2,0,0)$ & 109120648 & 19 & 5 & 3329789120\\
22 & 18 & $(0,2,0,0,0,1,0)$ & 163601438 & 19 & 9 & 5223089872\\
23 & 18 & $(0,1,0,0,1,0,0)$ & 11316305 & 19 & 9 & 294647080\\
24 & 18 & $(0,0,0,1,0,0,0)$ & 365750 & 19 & 6 & 7412944\\
25 & 18 & $(0,0,1,0,0,0,0)$ & 8645 & 19 & 4 & 121240\\
26 & 18 & $(1,0,0,0,0,0,0)$ & 133 & 19 & 2 & 968\\
27 & 18 & $(0,0,0,0,0,0,0)$ & 1 & 19 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}

\end{document}